\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,longtable,graphicx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{hyperxmp}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\theoremstyle{remark}

\fancypagestyle{plain}{\fancyhf{}\cfoot{\fontsize{8}{10}\selectfont Exact Miller cutoffs\enspace\textperiodcentered\enspace Candler\enspace\textperiodcentered\enspace v1.1.0}\rfoot{\small\thepage}}
\hypersetup{keeppdfinfo=true,pdfauthor={Justin Candler},pdftitle={Exact Integer Cutoffs in Deterministic Miller Primality Testing},pdfsubject={Research report, version 1.1.0},pdfkeywords={primality testing, exact integer cutoffs, quantitative transcendence, directed rounding, bit complexity},pdfversionid={1.1.0},pdfdate={2026-12-14},pdfcopyright={Copyright 2026 Justin Candler. Text and original data: CC BY 4.0.},pdflicenseurl={https://creativecommons.org/licenses/by/4.0/},pdflang={en}}

\title{Exact Integer Cutoffs in Deterministic Miller Primality Testing}
\author{Justin Candler\\\small Independent researcher, Nous Enterprises LLC\\\small ORCID: \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}}
\date{14 December 2026 --- Version 1.1.0}
\begin{document}\maketitle
\begin{abstract}
We bound the precision needed to compute the exact integer endpoint $K(n)=\lfloor 2(\ln n)^2\rfloor$ in a deterministic Miller schedule. For an integer $n\ge 2$ of binary length $b$, the quantitative Hermite--Lindemann theorem of Nesterenko and Waldschmidt gives a distance of at least $\exp[-350000b\ln(6b)]$ from $2(\ln n)^2$ to the nearest integer. A directed dyadic Horner algorithm uses $O(b\log b)$ working bits and $O(b^3\log^3 b)$ schoolbook bit operations. It reproduces all 7,854 archived transition-neighbor endpoints and agrees with wider enclosures on 224 additional inputs through 8,192 bits. For $2\le n\le 2^{64}$ the ideal final-rounding census identifies 1,748 nonempty intervals containing 4,185,541 integers. Actual binary64 evaluation can also undershoot. On one Linux input, changing only the squaring operation changes the endpoint. No tested primality verdict changed. The arithmetic bound is unconditional. The associated Miller witness guarantee retains its analytic hypothesis, and a proven conservative schedule can avoid exact floor computation.
\end{abstract}

\clearpage
\section{The numerical contract}
Miller's deterministic primality criterion is an analytic-to-arithmetic implication: a sufficiently small strong witness exists for every odd composite, under the relevant hypothesis \citep{miller1976,bach1990}. The classical coefficient-two witness guarantee is used here under its stated generalized Riemann hypothesis assumption. The FM-06 parent monograph discusses a related formal development \citep{fm06}; this paper does not certify the discharge of that development's global premises. The exact-cutoff results below are unconditional statements about integers and real logarithms. The related explicit subgroup estimates of Lamzouri, Li and Soundararajan \citep{lls} address the mathematical bound. A parallel Lean development, \texttt{amrehan/grh-miller}, uses an integer upper schedule \citep{amrehan}. We make no firstness claim for the deterministic algorithm or the coefficient-two witness theorem.

Write $x(n)=2(\ln n)^2$ and $K(n)=\lfloor x(n)\rfloor$ for $n\ge2$. Here $\ln$ denotes the natural logarithm. The integer-floor specification asks that the computed endpoint equal $K(n)$. A weaker but sufficient coverage specification asks that it be at least $K(n)$. These must not be conflated with the necessary-and-sufficient specification that the output boolean equal primality.

For an odd input $n>2$, decompose $n-1=2^s d$ with $d$ odd. A base $1<a<n$ exposes compositeness if it has a nontrivial common factor with $n$, or if the usual strong probable-prime congruences fail: $a^d\not\equiv1\pmod n$ and $a^{2^r d}\not\equiv-1\pmod n$ for all $0\le r<s$. A prime passes every such base. Where the coefficient-two theorem supplies a rejecting base in $1<a<n$ with $a\le x(n)$, testing through $\min(n-1,K(n))$ includes it. This is a conditional implication from the witness bound, separate from its analytic or formal proof. The reference decision procedure rejects 0 and 1, accepts 2 and rejects every larger even integer; the remaining small odd inputs use the same capped base range. This formulation states precisely the arithmetic premise used here; it does not infer the witness theorem from finite tests.

A computed endpoint below $K(n)$ removes one or more bases from the prescribed sufficient schedule. That may invalidate the coverage argument, but need not change a verdict: the omitted bases may be redundant. A larger endpoint is also compatible with correctness if the range is capped below $n$ and the usual strong-witness predicate is used. It can increase work. The exact logarithmic endpoint is therefore a schedule-refinement objective, not a necessary condition for a correct deterministic test.

\section{Exact rational enclosure and termination}
For $n\ge2$, let $k=\lfloor\log_2 n\rfloor$ and $p=2^k$. Then
\[
 \ln n=k\ln2+2\operatorname{atanh}\left(\frac{n-p}{n+p}\right),
 \qquad \ln2=2\operatorname{atanh}(1/3).
\]
For $0\le t\le1/3$,
\begin{align*}
 L_m(t)&=2\sum_{i=0}^{m-1}\frac{t^{2i+1}}{2i+1},\\
 U_m(t)&=L_m(t)+\frac{2t^{2m+1}}{(2m+1)(1-t^2)}.
\end{align*}
The positive power series and geometric tail bound prove $L_m(t)\le2\operatorname{atanh}(t)\le U_m(t)$. Both bounds are rational and converge. Multiplying the enclosure for $\ln2$ by $k$ and adding the enclosure for the second term gives nonnegative bounds $l_m,u_m$ for $\ln n$. Thus $2l_m^2\le x(n)\le2u_m^2$. Exact rational arithmetic or scaled integers with directed rounding implement the inequalities without reliance on floating-point logarithms.

\begin{theorem}[Pointwise termination]\label{thm:term}
For each natural $n\ge2$, any refinement that makes both rational enclosure endpoints converge to $x(n)$ eventually yields equal endpoint floors. The common floor is $K(n)$.
\end{theorem}
\begin{proof}
If $x(n)$ were an integer (indeed rational), the positive real $\ln n$ would be nonzero algebraic, since its square would be rational. Hermite--Lindemann says the exponential of a nonzero algebraic number is transcendental \citep{hermite}, whereas $\exp(\ln n)=n$ is algebraic. Therefore $x(n)$ lies strictly between consecutive integers. Its positive distance to both boundaries gives an open interval in which both enclosure endpoints must eventually lie. Monotonicity of floor proves the result.
\end{proof}

Pointwise termination follows from the displayed ordinary mathematical argument. We do not rely on the status of a parent formalization for this result. Qualitative nonintegrality alone gives no uniform precision bound. Section~\ref{sec:quant} obtains such a bound from a quantitative transcendence theorem and analyses a specific directed-integer algorithm. An implementation with a fixed precision cap must either certify floor equality, report an unresolved case, or fall back to a separately verified upper schedule. A finite observation of adequate precision is not an all-input theorem.

A simple conservative alternative uses $b=\lfloor\log_2 n\rfloor+1$. Then $\ln n<b\ln2$ and $2(\ln2)^2<1$ (for example by the positive series bound at $1/3$). Hence $K(n)<b^2$. Testing all bases through $\min(n-1,b^2)$ therefore covers the exact schedule, with no logarithm calculation. Its excess relative to $K(n)$ near $n=2^b$ is asymptotically $1/(2\ln^2 2)-1\simeq4.07\%$, before capping or early rejection. In \texttt{amrehan/grh-miller} the integer schedule is $2(\lfloor7b/10\rfloor+1)^2$; it also covers the bound because $\ln2<0.7$. Both are sufficient alternatives; neither purports to compute the exact floor. A quantitative performance comparison would need matched complete executions on appropriate prime and composite cohorts, not just counts of scheduled bases.

\section{Relation to exact-rounding methods}
The difficulty of deciding a discrete rounding result from a real approximation is classical. Lef\`evre, Muller and Tisserand \citep{lefevre1997} use the Nesterenko--Waldschmidt estimate to bound the precision required for correctly rounded elementary functions, and investigate exhaustive searches for difficult inputs. Their work already separates qualitative termination, effective worst-case precision, and practically observed difficult cases. Those distinctions also apply to an integer floor. The general use of transcendence measures to justify exact rounding is therefore prior work, not a methodological novelty of this paper.

The present specialization treats the composite expression $2(\ln n)^2$ for integers of unbounded binary length. Its nearest integer $m$ leads to the algebraic comparison point $\sqrt{m/2}$, whose degree is at most two and whose height grows only logarithmically with the input length. This yields an explicit uniform precision bound for the chosen cutoff, together with a directed-integer reference algorithm and a finite transition census. We claim neither the first use of adaptive enclosure nor the first application of a transcendence estimate to rounding. A bounded literature review does not establish priority for every instance of this particular specialization.

Brent's elementary-function algorithms \citep{brent} provide substantially faster asymptotic approximation than the simple Horner routine analyzed here. GNU MPFR supplies directed and correctly rounded operations at user-selected precision \citep{mpfr}; a correctly rounded logarithm followed by separately rounded arithmetic is still a sequence of operations, and does not automatically compute the floor of the exact composite expression. An alternative implementation must propagate an enclosure for the whole expression or use a proved upper schedule. The schoolbook complexity bound below belongs to the stated reference algorithm and is not an optimality claim or a performance comparison with MPFR.

\section{Uniform separation and bit complexity}\label{sec:quant}
High-precision approximation of logarithms is classical; in particular Brent \citep{brent} gives much faster asymptotic elementary-function evaluation than direct Taylor summation. The extra question for a floor is how much precision suffices to determine the discrete result. A bound for homogeneous linear forms in logarithms with integer coefficients does not immediately address approximation of $\ln n$ by an algebraic number $\sqrt{m/2}$. We use the quantitative Hermite--Lindemann estimate of Nesterenko and Waldschmidt \citep[Theorem 1]{nw}, which bounds $|e^\theta-\alpha|+|\theta-\beta|$ for algebraic $\alpha,\beta$ and nonzero $\theta\in\mathbb C$. Its parameters satisfy $D=[\mathbb Q(\alpha,\beta):\mathbb Q]$, $E\ge e$, $\ln A\ge\max(h(\alpha),D^{-1})$, and $\ln B\ge h(\beta)$, where $h$ is absolute logarithmic Weil height. We specialize the published estimate rather than assert a new transcendence measure.

\begin{theorem}[Effective separation]\label{thm:sep}
For integer $n\ge2$, put $b=\lfloor\log_2 n\rfloor+1$ and $x=2(\ln n)^2$. Then
\[
 \operatorname{dist}(x,\mathbb Z)\ge \exp[-350000b\ln(6b)].
\]
\end{theorem}
\begin{proof}
Take $m$ a nearest integer to $x$, $\theta=\ln n$, $\alpha=n$ and $\beta=\sqrt{m/2}$ (nonnegative root). Since $n\ge2$, $b\ge2$ and $x\ge2(\ln2)^2>1/2$, so $m\ge1$. Also $x<b^2$ and $|m-x|\le1/2$, hence $m\le b^2\le2b^2$. Thus $D\le2$, $0\le\beta\le b$ and $h(\alpha)=\ln n<b$. The rational number $m/2$ has reduced numerator and denominator at most $\max(m,2)\le2b^2$; the height identity $h(\beta^2)=2h(\beta)$ gives $2h(\beta)=h(m/2)\le\ln(2b^2)$. In particular $h(\beta)\le\ln(2b)$. Choose $E=e$, $A=e^b$ and $B=2b$. All hypotheses of the main theorem hold. Since $e^\theta=\alpha$, its first error term vanishes. With $\theta_+=\max(1,|\theta|)$, the negative exponent in the bound for $|\theta-\beta|$ has magnitude
\begin{align*}
 211D&\bigl(\ln B+\ln\ln A+4\ln D+2\ln(E\theta_+)+10\bigr)\\
 &\cdot(D\ln A+2E|\theta|+6\ln E)\\
 &\cdot(3.3D\ln(D+2)+\ln E)(\ln E)^{-2}.
\end{align*}
The coefficient in the cited theorem is the integer $211$. The first parenthesis is at most $4\ln b+5\ln2+12<8\ln(6b)$ for $b\ge2$: the difference is increasing in $b$ and at $b=2$ equals $8\ln6-\ln2-12>0$. The second is at most $2b+2eb\ln2+6<9b$ (use $2e\ln2<4$ and $6\le3b$). The third is at most $6.6\ln4+1<11$, and $\ln E=1$. The total is less than $211\cdot2\cdot8\cdot9\cdot11\,b\ln(6b)=334224b\ln(6b)$. The stated rounded constant is conservative. Finally
\[
 |x-m|=2|\theta-\beta|(\theta+\beta)\ge |\theta-\beta|,
\]
since $2\theta\ge2\ln2>1$. This proves the bound. As a redundant check on the choice of transcendence result, the authors' Theorem 5(2), with $\ln A=3b$ and $E=e$, also applies: its parameter $D^{-1}|\beta|E$ is at most $eb<3b$, and its exponent is less than $7\cdot10^6b\ln(6b)$. The main theorem gives the tighter displayed bound without needing that specialization.
\end{proof}

This is a uniform estimate in both the input integer and the nearest integer $m$. A bound whose constant is allowed to depend arbitrarily on $n$ would not give the required uniform bit complexity. The constant above is not optimized and is far larger than observed working precisions.

\begin{theorem}[Directed-integer cutoff algorithm]\label{thm:bits}
With schoolbook integer arithmetic there is an algorithm computing $K(n)$ in $O(b^3(\log b)^3)$ bit operations and $O(b\log b)$ working bits, for $n\ge2$ of binary length $b$. An adaptive doubling schedule uses the same asymptotic upper bound.
\end{theorem}
\begin{proof}
Let $p\ge6$ be working precision, $S=2^p$, and $M=\lceil p/3\rceil$. For $t=a/d\in[0,1/3]$ evaluate the finite Horner sum for $2\operatorname{atanh}t$ with directed integer rounding. Start $L_M=U_M=0$ and use, for $i=M-1,\ldots,0$,
\begin{align*}
 L_i&=\left\lfloor\frac S{2i+1}\right\rfloor+\left\lfloor\frac{a^2L_{i+1}}{d^2}\right\rfloor,\\
 U_i&=\left\lceil\frac S{2i+1}\right\rceil+\left\lceil\frac{a^2U_{i+1}}{d^2}\right\rceil.
\end{align*}
Induction encloses the exact scaled Horner sum. Its interval width obeys $U_i-L_i\le3+(U_{i+1}-L_{i+1})/9$, hence is less than 4. The output endpoints are
\[
 \left\lfloor\frac{2aL_0}d\right\rfloor,\quad
 \left\lceil\frac{2aU_0}d\right\rceil+1.
\]
The omitted positive series tail is bounded by
\[
 \frac{2t^{2M+1}}{(2M+1)(1-t^2)}
 \le \frac{3}{4(2M+1)}9^{-M}\le9^{-M}\le2^{-3M}\le1/S.
\]
Thus the final extra unit covers the tail after scaling by $S$. The resulting integer width is at most 8 (a deliberately loose bound). Apply this construction to $t=1/3$ and $t=(n-2^k)/(n+2^k)$, where $k=b-1$. Summing the appropriately scaled endpoints encloses $\ln n$ with width at most $8b/S$; the endpoints are nonnegative and the upper endpoint is at most $b\ln2+8b/S<b$. Consequently the interval for $x=2(\ln n)^2$ has width at most $32b^2/S$. Define
\[
 s=350000b\lceil\log_2(6b)\rceil,\qquad
 p_*=s+2\lceil\log_2 b\rceil+6.
\]
Theorem~\ref{thm:sep} gives $\operatorname{dist}(x,\mathbb Z)\ge2^{-s}$. At $p=p_*$ the width is at most $2^{-s-1}$, so the exact floors of the two rational endpoints agree. This certifies $K(n)$ with no floating-point operation. The integer precision cap is computable from bit lengths and does not require evaluating a logarithm.

Each Horner step manipulates $O(p+b)$-bit integers: $a,d$ have $O(b)$ bits, the scaled accumulators have $p+O(1)$ bits before the final multiplication by $k$, and $2i+1$ has $O(\log p)$ bits. With schoolbook multiplication and division each step costs $O((p+b)^2)$ bit operations; there are $O(p)$ steps. The final squared integer comparison has the same operand-size order. Thus $p_*=O(b\log b)$ gives the stated bit bound and linear-in-precision working storage. Doubling $p$ starting at 32, truncating the last step at $p_*$, sums a geometric sequence of polynomial costs and has the same bound. The theorem concerns this bounded algorithm, not the particular complexity of the prior Lean implementation.
\end{proof}

The supplied \texttt{exact\_cutoff.py} implements the directed Horner recurrence with exact integer floor division. On all 7,854 archived boundary inputs the resulting floors matched the exact archived values: 1,266 resolved at 32 bits, 4,911 at 64 bits and 1,677 at 128 bits. In a separately generated fixed-seed cohort of 224 integers (32 at each of 128, 256, 512, 1,024, 2,048, 4,096 and 8,192 bits), all returned floors agreed with a wider directed enclosure. These tests exercise the implementation and do not establish the worst-case bound; that bound follows from the analytic estimate and arithmetic proof above. The proof is presently conventional mathematics, not a machine-checked complexity theorem. An implementation using a different logarithm routine needs its own accuracy and complexity argument. We have not measured whether exact refinement outperforms a conservative schedule in a complete primality-testing workload.

\section{An exhaustive boundary construction in a finite range}
We use $N=2^{64}$. Since $x(n)$ is increasing, each integer level $j\in\{1,\ldots,K(N)\}$ has a first natural integer
\[
 b_j=\min\{n\ge2:x(n)>j\}.
\]
The strict sign is equivalent to weak comparison by Theorem~\ref{thm:term}. Each transition can be certified by exact inequalities $x(b_j-1)<j<x(b_j)$, using the domain extension to $n=1$ for a boundary if needed. The parent archive \citep{parent} gives all $b_j$. We check their consecutiveness in level, their range, and the two sides, rather than treating a high-precision approximate exponential as a proof of the integer transition. Several levels can be crossed by one integer step, and duplicate neighboring inputs are removed. Here $K(N)=3935$, with 3933 distinct locations. The resulting corpus consists of the union of both neighbors and the domain endpoints, totaling 7854 distinct inputs.

Even ideal rounding of the \emph{final} real expression to binary64 can cross an integer boundary. Let $f_j$ denote the binary64 predecessor of the exactly representable integer $j$, and let $h_j=(f_j+j)/2$. With $j\le3936$, the integer boundaries and their predecessors are representable and all midpoints are exact rationals. The real $x(n)$ cannot equal a rational midpoint by the preceding proof. A correctly rounded final value can round up from the floor $j-1$ to $j$ precisely when $h_j<x(n)<j$. Define $a_j$ as the least integer $n\ge2$ with $x(n)>h_j$. A nonempty interval is $[a_j,b_j)$, intersected with $[2,N]$. The same exact inequality tests certify endpoints, or verify emptiness using $x(b_j-1)<h_j$. The next possible boundary beyond $K(N)$ is also checked. Because each integer boundary is exactly representable in this range, correctly rounding the final exact value cannot decrease its floor. Undershoot of a multistep expression is therefore a different phenomenon, introduced before the final rounding of $x$.

\begin{table}[htbp]\centering\small
\begin{tabular}{lr}\toprule
Quantity & Count\\\midrule
Integer levels certified & 3,935\\
Distinct transition locations & 3,933\\
Distinct transition-neighbor inputs & 7,854\\
Nonempty ideal final-rounding intervals & 1,748\\
Integers in their union & 4,185,541\\
Odd integers in their union & 2,092,750\\
Largest interval width (level 3,935) & 23,524\\\bottomrule
\end{tabular}
\caption{Exact finite-range boundary and ideal-rounding census. These intervals are not a census of the behavior of an actual multioperation floating-point implementation.}\label{tab:ideal}
\end{table}

The independent implementation in \path{code/recheck_cutoffs.py} evaluates the series by integer Horner recurrences with 288-bit scale and 88 terms; each division has separate lower and upper directed integer rounding and a proved remainder bound. The parent uses a different 320-bit, 80-term computation. The new code verifies all levels, all nonempty intervals, all absent intervals and the next boundary above $N$. The counts in \cref{tab:ideal} are reproduced exactly. The census is exhaustive for this ideal-rounding question and range, not a uniform random error sample.

\section{Observed platform and operation dependence}
The archived reference expression is the Python evaluation of \texttt{int(2*math.log(n)**2)}. Floating-point arithmetic involves input conversion, the transcendental implementation, exponentiation or multiplication, and final rounding. Goldberg's exposition of floating-point rounding \citep{goldberg} explains why a guarantee on each operation does not in general imply correct rounding of a composite expression. The Linux and Darwin measurements are recorded separately. The 8 December audit evaluated the boundary set on Linux x86-64 using Python 3.13.5 and glibc 2.41. A release verification on 10 December used Python 3.12.16 and glibc 2.41 and reproduced the exact census, all power and multiplication endpoints, and both operation-sensitive examples. On 14 December, Python 3.13.2 on arm64 macOS reproduced the 7,854 exact boundaries, 224 large-input comparisons and 390 rational enclosure checks. Its power expression gave 457 low and 1,269 high endpoints. The platform results remain observations on the stated environments.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrr}\toprule
Expression / environment & Below & Equal & Above\\\midrule
Archived Darwin, power &457&6128&1269\\
Archived Linux, power &457&6127&1270\\
8 December Linux, power &457&6127&1270\\
8 December Linux, \texttt{math.pow} &457&6127&1270\\
8 December Linux, multiplication &457&6128&1269\\\bottomrule
\end{tabular}
\caption{Endpoint comparison on the identical 7,854-input transition corpus. The 8 December and release-verification power results match the archived Linux results row for row. These are boundary-selected inputs.}\label{tab:platform}
\end{table}

The sole row where changing the squaring operation changes the 8 December Linux floor is $n=25{,}115{,}272{,}447{,}804$. Rational bounds locate its exact value at
\[
 x(n)=1903.999999999999999979029196989081834\ldots.
\]
The integer $n$ itself is exactly representable in binary64. The stored logarithm is \nolinkurl{0x1.edac054c8f94cp+4}; the rational enclosure lies strictly between the midpoints with its adjacent binary64 values, certifying that this logarithm is correctly rounded. The square from \texttt{l**2} and \texttt{math.pow(l,2)} is \nolinkurl{0x1.dc00000000000p+9}, whereas the product \texttt{l*l} is \nolinkurl{0x1.dbfffffffffffp+9}. The latter equals the nearest binary64 rounding of the exact square of the stored logarithm, checked with integer fractions. Multiplying by two is exact for these values. The resulting floors are 1904 and 1903. Thus on that host, and again in the release verification, holding the logarithm fixed and changing the squaring operation suffices to alter the endpoint. The original Darwin/Linux difference cannot be attributed solely to different logarithm implementations from these observations. A complete cross-platform causal explanation would require recording and comparing every intermediate operation on both historical environments.

At $n=96{,}685{,}482{,}341{,}217$, a different error has the opposite direction:
\[
 x(n)=2074.000000000000032463099719847833599\ldots.
\]
The stored logarithm \nolinkurl{0x1.019eb020ee283p+5} is likewise correctly rounded, but both tested squares lead to endpoint 2073. A correctly rounded intermediate logarithm does not prevent this undershoot. This input is divisible by three and already rejected at base two; the missing terminal base is not needed in this case. The two cases separate numerical mechanisms from mathematical decision consequences.

\section{Primality outcomes and implementation implications}
The archived tests report no changed decisions on the transition corpus. For the mismatched endpoints the recorded arithmetic checks include easy even inputs, odd composites with early witnesses, and passing inputs. The fresh independent predicate in the audit checks each mismatched case, with SymPy as an additional finite oracle, and reports zero decision differences and zero oracle disagreements. This is not a proof of universal equivalence of the approximate and exact schedules. It is also distinct from fixed-base results for a bounded word size: the study of strong pseudoprimes by Sorenson and Webster \citep{sorensonwebster} illustrates why finite range witness guarantees require their own specific arguments.

A safe specification for a deployed reference is one of (i) exact certified floor, (ii) integer conservative upper endpoint, (iii) approximate value plus a proved error enclosure and a conservative ceiling. Blindly adding one to the approximate floor is sufficient only under an appropriate bound on the possible underestimate; the observed one-unit discrepancies alone do not prove such a bound for all inputs or platforms. Likewise replacing \texttt{**2} with multiplication removes one observed disagreement but not the underestimates and does not establish exactness. An implementation audit should report integer-to-float conversion, logarithm values, square and scaling results, exact bound certificate, and tested range. A performance study should measure actual bases attempted and precision cost, separating prime cases from early-rejecting composites.

\section{Scope, reproducibility and attribution}
The separation and bit-complexity bounds are uniform in binary input length; the transition census is limited to $[2,2^{64}]$. The proof of the precision and complexity bounds is the ordinary mathematical argument in \cref{sec:quant}. The Python reference and finite audits do not certify a parent Lean development or replace an all-input machine-checked implementation proof. The operation sensitivity check was introduced in the preceding release; its integer rounding assertions and exact binary64 bit patterns are in \path{evidence/archived/operation-sensitivity.json}. The \href{https://github.com/nousentllc/riemann-hypothesis/tree/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/companion-revisions/archives}{archived companion materials} include the editable baseline and test inputs. Reconstruct the ZIP with \path{restore_archive.py}, retain its directory structure and use \path{correction_material/miller-cutoffs} as the working directory. It contains both generators, the adaptive algorithm and frozen inputs. Running \texttt{python -B run\_audits.py --output reproduced} regenerates the corpus and compares the exact results with the frozen inputs. A separate rational-series check verifies the adaptive enclosure on a deterministic set of endpoint and interior rational arguments. No claims are made about optimality of the coefficient, hardware-independent behavior of \texttt{pow}, or a measured error rate among randomly sampled inputs.

Justin Candler directed the research and takes responsibility for interpretation and release. Claude and Codex assisted with enclosure and transition experiments. ChatGPT assisted with the Horner audit, operation comparison, transcendence argument, complexity analysis, adaptive algorithm and writing. The earlier Lean work concerns the parent publication. The new derivations have not been formally checked or externally refereed.
\clearpage\section*{Publication information}\label{sec:publication}
\noindent\textbf{Version 1.1.0.} This edition places the precision bound in the context of earlier work on exact rounding and adds a macOS reproduction of the boundary tests. The DOI \href{https://doi.org/10.5281/zenodo.25071897}{10.5281/zenodo.25071897} identifies the preceding version 1.0.0. Cite the title, author, date and version above when referring to this revision.

\noindent\textbf{License.} Text and original data: Creative Commons Attribution 4.0 International. Original code: MIT. Third-party materials retain their stated licenses.

\noindent\textbf{Edition and relationship.} This is a standalone research report derived from one contribution in the earlier omnibus \emph{Three Verifiable Corrections}. The earlier public edition remains archived at \href{https://doi.org/10.5281/zenodo.24949053}{10.5281/zenodo.24949053}. The present source-and-evidence package identifies historical and fresh checks separately. External peer review is not claimed.

\subsection*{Scholarly Attribution and AI-Assisted Utilization}\small

This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:

\begin{itemize}\setlength{\itemsep}{0pt}
\item Attribute the relevant contributions to the original author(s).
\item Preserve the title, publication version, and canonical DOI.
\item Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.
\item Distinguish original contributions from independently derived extensions, interpretations, and modifications.
\item Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.
\item Include the original work in relevant bibliographies and downstream research artifacts.
\end{itemize}

Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).

This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.
\normalsize
\end{document}